\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,needspace,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Hh}{\mathcal H}

\newcommand{\divg}{\operatorname{div}}
\newcommand{\hess}{\nabla^2}

\newcommand{\dm}{\,\mathrm dm}
\newcommand{\ds}{\,\mathrm d\sigma}
\newcommand{\Lop}{\mathcal L}
\hypersetup{pdftitle={Sharp Neumann eigenvalue ratios in every dimension},pdfauthor={Zirun Nie},pdflang={en}}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
Sharp Neumann eigenvalue ratios in every dimension\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 3.0, 27 December 2026
\end{center}

\noindent\textbf{Abstract.}
We prove Henrot's conjecture that the \(k\)-th positive Neumann
eigenvalue of every bounded convex domain is at most \(k^2\)
times the first, in every dimension and for every \(k\).
For \(k\ge2\) equality occurs precisely on intervals and on
products of an interval with a convex domain whose first positive
eigenvalue is at least the \(k\)-th positive eigenvalue of the
interval. The bound extends to all compact
\(\mathrm{RCD}(0,\infty)\) spaces, including finite-dimensional
Alexandrov spaces of nonnegative curvature. On these spaces
near equality at any index at least two forces the first
eigenfunction and its gradient length close to the cosine and
sine on a uniform interval, with an error bound independent of
the index. If the ratio divided by \(k^2\) tends to one along an
unbounded subsequence, the space itself is a uniform interval.
In the smooth case
the main estimate controls the integral of the squared
gradient on each level of an eigenfunction by the corresponding
integral for an interval at the same fraction of Dirichlet energy.
We construct two vector fields whose terms involving normal
derivatives of the gradient length cancel at the prescribed level.
A change of variables then gives all the spectral comparisons at once.
A Lean proof establishes the Euclidean bound directly from the
variational definition, without a boundary regularity hypothesis.

\section{Henrot's conjecture and the equality cases}

For a nonempty bounded open convex set \(\Omega\subset\R^n\), write
\[
       0=\mu_0(\Omega)<\mu_1(\Omega)\le\mu_2(\Omega)\le\cdots
\]
for its Neumann eigenvalues, counted with multiplicity.
Henrot's Conjecture 3.2 in the AIM problem list \cite{AIM}
asks whether the second positive eigenvalue is at most four
times the first and, more generally, whether
\(\mu_k/\mu_1\le k^2\). The former question also appears as
Problem 10 in Ashbaugh's list \cite{Ash}.
Tang and Zhang \cite[Theorems 1.2 and 1.3]{TZ} proved the cases
\(k=2\) and \(k=3\) by weighted estimates for polynomials in a
first eigenfunction. We prove the full conjecture and determine
all equality cases.

\begin{theorem}\label{henrot}
For every such \(\Omega\) and every integer \(k\ge1\),
\begin{equation}\label{main}
                     \mu_k(\Omega)\le k^2\mu_1(\Omega).
\end{equation}
Fix \(k\ge2\). Equality holds on intervals. In dimension \(n\ge2\)
equality holds if and only if, up to a rigid motion,
\[
      \Omega=(0,L)\times\Sigma,\qquad
      \mu_1(\Sigma)\ge \frac{k^2\pi^2}{L^2},
\]
where \(\Sigma\) is a bounded open convex set in \(\R^{n-1}\).
\end{theorem}

For example, a rectangular box with one side of length \(L\)
and all other sides at most \(L/k\) attains equality. A transverse
mode at the upper threshold introduces multiplicity without
changing the value of \(\mu_k\).

The argument also gives the coefficient one in a
dimension-independent comparison for smooth weighted manifolds.
Let \(M\) be compact, connected and smooth with Riemannian metric
\(g_M\), measure \(\mathrm dm=e^{-U}\mathrm dV\) for a smooth real
function \(U\), and weighted Laplacian
\[
  \Lop f=\Delta f-\la\nabla U,\nabla f\ra .
\]
If there is a boundary we assume it is smooth, with
\(\mathrm{II}(v,v)=\la\nabla_v\nu,v\ra\ge0\) for all tangent
vectors \(v\) and outward unit normal \(\nu\).
The eigenvalues \(\mu_j\) of \(-\Lop\) have the same indexing
as above, with Neumann conditions when appropriate.

\begin{theorem}\label{weighted}
If \(\Ric+\hess U\ge0\), then \(\mu_k\le k^2\mu_1\)
for every integer \(k\ge1\).
\end{theorem}

For closed weighted manifolds Liu \cite{Liu} obtained the upper
bound \(641k^2\) for the ratio. We will prove the same sharp
bound as in Theorem~\ref{weighted} on all nontrivial compact
\(\mathrm{RCD}(0,\infty)\) spaces, including finite-dimensional
Alexandrov spaces of nonnegative curvature
(Theorem~\ref{metric}). The argument in Section~\ref{sec:metric}
uses the heat flow and allows singular parts of the distribution
of an eigenfunction.

The last two sections address stability and rigidity.
After the normalization \(\mu_1=1\), exact equality at index
\(k\ge2\) forces all the eigenvalues below \(k^2\) to be simple
and equal to the squares of the integers from zero to \(k-1\).
For near equality at a large index, Theorem~\ref{concth} produces
a single \(1\)-Lipschitz coordinate on an interval through which
every real \(1\)-Lipschitz function on the space approximately
factors. Both conclusions allow the dimension to vary.

Even among closed flat manifolds
the coefficient one is sharp. Take the torus with coordinates
of periods \(2\pi,2b\), and divide by the free isometric involution
\((x,y)\mapsto(-x,y+b)\). If \(\pi/b>k\), every Fourier mode
depending on \(y\) has eigenvalue above \(k^2\), and the invariant
modes below or at \(k^2\) are spanned by \(1,\cos x,\ldots,\cos kx\).

\subsection{The interval comparison at a level}

We work under the hypotheses of Theorem~\ref{weighted}.
By rescaling the metric and eigenfunction we may take
\begin{equation}\label{norm}
    -\Lop u=u,\qquad \int_M|\nabla u|^2\dm=1 .
\end{equation}
For the level estimate \(u\) may be a real eigenfunction of any
positive eigenvalue before rescaling. Write \(z=|\nabla u|\) and
\(\mathrm d\sigma=e^{-U}\mathrm d\Hh^{n-1}\) on interior levels.
For \(\min u<x<\max u\), define
\[
  y(x)=\int_{\{u<x\}}z^2\dm,\qquad
  q(x)=\int_{\{u=x,\ z>0\}\cap M^\circ}z^2\ds .
\]
The comparison function \(\Phi\) on \([0,1]\) is given by
\begin{equation}\label{interval}
  Y(\alpha)=\frac{\alpha-\sin\alpha\cos\alpha}{\pi},\qquad
  \Phi(Y(\alpha))=\frac2\pi\sin^2\alpha,\qquad 0\le\alpha\le\pi.
\end{equation}
For \(u(\alpha)=-\sqrt{2/\pi}\cos\alpha\) on \((0,\pi)\),
the energy up to \(\alpha\) is \(Y(\alpha)\) and the squared
gradient at \(\alpha\) is \(\Phi(Y(\alpha))\).

\begin{theorem}\label{level}
Under \eqref{norm}, at every interior level value \(x\),
\begin{equation}\label{qbound}
                           q(x)\le \Phi(y(x)).
\end{equation}
\end{theorem}

At a zero level it is natural to apply a divergence estimate
separately on the positive and negative sets. At an arbitrary
level the two parts need different coefficients. For instance
a cut close to the maximum of the interval cosine leaves very
little energy above the cut. To recover its squared gradient one
must weight that small part much more heavily. The two coefficients
are prescribed by the tangent line to \(\Phi\). In each part our
field has components along the gradients of the eigenfunction
and of its gradient length. The latter component contributes a
normal derivative of \(z\) at the cut, with no controlled sign.
We choose the data of two first-order equations so that these
terms agree in magnitude. Their cancellation works separately
at each possible value of \(z\).

\section{The spectral comparison on smooth manifolds}

We first derive Theorem~\ref{weighted} from Theorem~\ref{level}.
Take \(u\) in \eqref{norm} to be a first positive eigenfunction
and put \(I=(\min u,\max u)\). On regular levels define
\[
                 p(x)=\int_{\{u=x\}}z\ds,\qquad
                 r(x)=\int_{\{u=x\}}z^{-1}\ds .
\]
Here and below level integrals are over the interior.
The critical set has volume zero. At a critical point with
\(u\ne0\), the trace equation gives \(\hess u\ne0\), so the
critical set lies locally in a hypersurface. At zeros one may
use the interior nodal set theorem for elliptic equations
\cite{HardtSimon}. Thus by coarea the images of \(z^2\dm\) and
\(\mathrm dm\) under \(u\) have densities \(p\) and \(r\),
respectively. In particular \(y'=p\) almost everywhere.
The weak eigenfunction equation tested against functions of \(u\)
gives
\begin{equation}\label{pprime}
  \int_I p(x)\psi'(x)\dd x=\int_I xr(x)\psi(x)\dd x .
\end{equation}
Since this holds for all smooth \(\psi\) on \(\overline I\),
\(p\) has an absolutely continuous representative, vanishes at
the two ends and satisfies \(p'=-xr\). It is positive on \(I\)
by integration from the left for \(x\le0\) and from the right
for \(x\ge0\), since \(u\) takes both signs and every nonempty
open subinterval has positive preimage measure. Therefore \(y\)
is strictly increasing from zero to one.

Hölder's inequality gives \(p^3\le r q^2\). Consequently
\begin{equation}\label{D}
      D(y(x)):=p(x)^3/r(x)\le\Phi(y(x))^2
                    \quad\text{for almost every }x\in I.
\end{equation}
This coefficient governs the norm of a one-dimensional adjoint.
For integer \(k\ge1\) consider the \(k\)-dimensional space
\begin{equation}\label{modes}
       h(Y(\alpha))=\sum_{j=1}^k b_j
                        \frac{\sin(j\alpha)}{\sin\alpha}.
\end{equation}
These functions are bounded and absolutely continuous on \([0,1]\).
Indeed each quotient is a polynomial in \(\cos\alpha\), and
the change of variables has positive derivative in the interior,
with integrable inverse derivative. Put
\[
 f(x)=\int_0^x h(y(s))\dd s,\qquad
 w(x)=xh(y(x))-\frac{p(x)^2}{r(x)}h'(y(x)).
\]
Values on exceptional null sets are immaterial. For any constant
\(b\), integration by parts using \eqref{pprime} yields
\begin{align}
 \int_I r w(f+b)\dd x&=\int_0^1 h^2\dd y,\notag\\
 \int_I r w^2\dd x
 &=\int_0^1\big(h^2+D(h')^2\big)\dd y.             \label{adj}
\end{align}
For the first identity use \(r w=-(p h(y))'\), with derivative
in \(x\). In the second the cross term integrates as
\(-\int_I xp(h(y)^2)'\dd x=\int_I(p-x^2 r)h(y)^2\dd x\).
There are no endpoint terms since \(p=0\) there.
The squared derivative term is integrable by \eqref{D} and the
following computation.

With \(H(\alpha)=h(Y(\alpha))\), the identities
\(Y'(\alpha)=\Phi(Y(\alpha))\) and \eqref{modes} give
\begin{align}
 \int_0^1 h^2\dd y &= \frac2\pi\int_0^\pi(H\sin\alpha)^2\dd\alpha
                         =\sum_{j=1}^k b_j^2,\notag\\
 \int_0^1(h^2+\Phi^2(h')^2)\dd y
      &=\frac2\pi\int_0^\pi |(H\sin\alpha)'|^2\dd\alpha
                         =\sum_{j=1}^k j^2 b_j^2.     \label{forms}
\end{align}
The second line follows by expanding the square and integrating
the mixed term by parts. Cauchy--Schwarz in \eqref{adj} now gives
\begin{equation}\label{trial}
 \int_M|\nabla f(u)|^2\dm
     =\int_0^1 h^2\dd y\le k^2\int_M(f(u)+b)^2\dm .
\end{equation}
The trial functions \(f(u)+b\) form a space of dimension \(k+1\)
by the first equality in \eqref{trial}. The min--max principle
proves Theorem~\ref{weighted}.

We retain the following observation for the equality case.
If \(\Phi^2-D\ge\delta>0\) on an interval \(J\subset(0,1)\)
of length at least \(\delta\), up to null sets, then for every
fixed \(k\ge2\)
\begin{equation}\label{strictgap}
              \mu_k\le k^2-\varepsilon(k,\delta)
                      \qquad\text{when }\mu_1=1,
\end{equation}
with \(\varepsilon(k,\delta)>0\).
In fact the upper bound from \eqref{forms} for the second
integral in \eqref{adj} loses at least
\(\delta\int_J(h')^2\dd y\). Equality with \(k^2\) on the unit
coefficient sphere would require only the \(k\)-th coefficient
to be nonzero, and its function is nonconstant on every interval.
The loss is uniform by compactness of the unit sphere and the
possible endpoints of intervals of length \(\delta\). For
continuity one can use the middle half of each such interval,
which stays away from both endpoints of \([0,1]\).

\section{A divergence inequality with prescribed data}\label{secfield}

For a function \(v\) satisfying \(-\Lop v=v\), put
\(z=|\nabla v|\). We work on one side \(v\le a\) of a prescribed
level. The two choices later will be \(v=u,\ a=x\) and
\(v=-u,\ a=-x\). The fields will depend on an auxiliary angle
whose value at \(v=a\) is prescribed as a function of \(z\).

\subsection{The characteristic equation}

A trajectory traced back from a positive height may end at height
zero. To reach every small height even just below the initial line,
we let the initial angle tend to \(-\pi/2\) there.

\begin{lemma}\label{lem:traceflow}
Let \(a\in\mathbb R\), and let
\(\theta:(0,\infty)\to(-\pi/2,\pi/2)\) be smooth and nondecreasing,
constant for large arguments and tending to \(-\pi/2\) at zero.
There is a smooth function \(\phi\) on \(v\le a,\ z>0\),
smooth up to \(v=a\), satisfying
\[
 z\phi_v+(v-2z\tan\phi)\phi_z=1,\qquad
 \phi(a,z)=\theta(z),\qquad
 -\pi/2<\phi\le\sup\theta,\quad \phi_z\ge0 .
\]
\end{lemma}

\begin{proof}
Write \(w=a-v\). From each height \(\xi>0\) solve
\[
 Z_w=-\frac{a-w}{Z}+2\tan\psi,\qquad
 \psi_w=-\frac1Z,\qquad
 (Z,\psi)|_{w=0}=(\xi,\theta(\xi)).
\]
As long as \(Z>0\) and \(|\psi|<\pi/2\), both off-diagonal
entries of the linearized system are positive. It follows that
\(Z_\xi>0\) and \(\psi_\xi\ge0\). Indeed, the variational equation
starts at \((1,\theta'(\xi))\). Positive integrating factors
remove its diagonal entries, so the first component stays
positive and the second becomes positive for \(w>0\).
The same argument for the difference of two trajectories,
using the Jacobian averaged on the segment between them, orders
their heights strictly for as long as they both exist.

We check the range of the parametrization. For fixed \(\xi\) put
\[
 \vartheta=\theta(\xi),\qquad
 m=\frac{\xi}{\cos\vartheta},\qquad
 b=\frac{a-\xi\tan\vartheta}{\cos\vartheta},\qquad
 \tau=\vartheta-\psi .
\]
Since \(dw/d\tau=Z\), we obtain by direct differentiation
\begin{align*}
 v&=(m-b\tau)\sin(\vartheta-\tau)+b\cos(\vartheta-\tau),\\
 Z&=(m-b\tau)\cos(\vartheta-\tau).
\end{align*}
Stop at \(\tau_*=\vartheta+\pi/2\), or at \(m/b\) if \(b>0\)
and this value is smaller. Then \(Z\) tends to zero at the
endpoint, and \(v\) decreases strictly until it reaches
\(e(\xi)=v(\tau_*)\). This terminal value is continuous in \(\xi\).
It is nonincreasing, since a higher trajectory ending earlier
would violate the strict ordering before that endpoint.

For small \(\xi\) put \(\alpha=\vartheta+\pi/2<\pi/2\).
Throughout \(0\le\tau\le\tau_*\le\alpha\) we have
\[
 0\le Z=
 \bigl(\xi(1+\tau\tan\vartheta)-a\tau\bigr)
 \frac{\sin(\alpha-\tau)}{\sin\alpha}
 \le \xi+|a|\alpha .
\]
Thus \(0\le a-e(\xi)\le\alpha(\xi+|a|\alpha)\to0\).
For large \(\xi\) the angle \(\vartheta\) is fixed. Since
\(1+(\vartheta+\pi/2)\tan\vartheta>0\), the endpoint is then
\(\tau_*=\vartheta+\pi/2\) and \(e(\xi)\to-\infty\).
For negative \(\vartheta\) the strict inequality just used is
\(\alpha\cot\alpha<1\) with \(0<\alpha<\pi/2\).

Fix \(v<a\). The trajectories reaching \(v\) with positive height
are therefore indexed by an interval \((\xi_*,\infty)\) with
\(\xi_*>0\). Their heights tend to zero as \(\xi\downarrow\xi_*\).
Indeed \(e(\xi_*)=v\), and by continuity any limiting parameter
\(\tau\) must be the terminal one on that trajectory, by strict
decrease of \(v\). The heights tend to infinity as \(\xi\to\infty\).
On the fixed time interval \(0\le w\le a-v\), while \(Z\ge\xi/2\)
the angle stays within \(2(a-v)/\xi\) of its fixed initial value.
Hence \(Z_w\) stays bounded independently of large \(\xi\), and
the height stays above \(\xi/2\) throughout the interval.

Consequently there is exactly one initial height giving
\(Z(a-v,\xi)=z\) for any \(z>0\). The implicit function theorem
and \(Z_\xi>0\) give smooth dependence, including at \(v=a\).
Setting \(\phi(v,z)=\psi(a-v,\xi)\) yields
\(\phi_z=\psi_\xi/Z_\xi\ge0\), and the system gives the stated
equation and angle bound.
\end{proof}

\subsection{The field and its nonnegative remainder}

For \(t\in\R\) define
\begin{equation}\label{Adef}
  A(t)=\tfrac12\big((1+t^2)(\arctan t+\pi/2)+t\big),\qquad
  B(t)=A'(t)=1+t(\arctan t+\pi/2).
\end{equation}
The divergence calculation will use both identities below.
\begin{equation}\label{AB}
 (1+t^2)B-2tA=1,\qquad (1+t^2)B'=2A.
\end{equation}
In fact, when \(t=-\cot\alpha\), \(0<\alpha<\pi\), we have
\(A(t)=\int_0^\alpha\sin^2 s\dd s/\sin^2\alpha>0\).
Thus \(B\) increases strictly from zero to infinity.
Both \(A-tB\) and \(B\) tend to zero as \(t\to-\infty\),
by expansion at \(\alpha=0\).

Use any angle from Lemma~\ref{lem:traceflow}, and put
\(t=\tan\phi(v,z)\). Define
\begin{equation}\label{field}
  F=(A-tB)z+\tfrac12 v B,\qquad G=-\tfrac12 z B,\qquad
               X=F\nabla v+G\nabla z .
\end{equation}
For \(z>0\) set \(e=\nabla v/z\), \(H=\hess v(e,e)\) and
\[
  \mathcal B_v=(H+v)^2+|\hess v|^2-|\nabla z|^2 .
\]
Since \(\nabla z=\hess v(e,\cdot)^\sharp\), this is nonnegative.
We use the weighted divergence
\(\divg_m X=\divg X-\la\nabla U,X\ra\).

\begin{proposition}\label{divbound}
Under the curvature condition in Theorem~\ref{weighted}, the field
\eqref{field} satisfies
\begin{equation}\label{divest}
          \divg_m X\le z^2-\tfrac14 B(t)\mathcal B_v
                  \qquad(v\le a,\ z>0).
\end{equation}
If \(\partial_\nu v=0\), then
\(\la X,\nu\ra\ge0\) on the part of the exterior boundary
where the field is defined.
\end{proposition}

\begin{proof}
The weighted Bochner identity and the eigenfunction equation give
\[
 z(\Lop z+z)=|\hess v|^2-|\nabla z|^2+
                    (\Ric+\hess U)(\nabla v,\nabla v)\ge0 .
\]
As \(G_z=-(B+zB't_z)/2\le0\) and
\(\la\nabla v,\nabla z\ra=zH\), the divergence is at most
\begin{equation}\label{expand}
 z^2F_v-vF-zG+zH(F_z+G_v)+G_zH^2
          -\tfrac12 B\big(|\hess v|^2-|\nabla z|^2\big).
\end{equation}
All subscripts here are partial derivatives in the two scalar
arguments. Let \(d=H-v+2zt\). The terms containing derivatives
of \(t\) in the first five terms of \eqref{expand} sum to
\[
    -\tfrac12 z B' d(zt_v+H t_z)
        =-z A d-\tfrac12 z B't_z d^2.
\]
This uses the characteristic equation
\(zt_v+(v-2zt)t_z=1+t^2\) and \eqref{AB}. The terms with
\(t\) held fixed are
\[
          B\big(z^2-(v^2+H^2)/2\big)+z(A-tB)(H-v).
\]
Combining with \(-z A d\) and using the first identity of
\eqref{AB} leaves
\[
       z^2-\tfrac12 B\big((H+tz)^2+(v-tz)^2\big).
\]
Since \(t_z\ge0\), the remaining term
\(-zB't_z d^2/2\) is nonpositive. The sum of the two squares
controls \((H+v)^2/2\), proving \eqref{divest}.
Finally \(\partial_\nu z=-\mathrm{II}(\nabla v,\nabla v)/z\le0\)
by tangential differentiation of the boundary condition, and
\(G\le0\).
\end{proof}

\section{Matching the fields at a level}\label{matching}

Fix \(x\in I\). For any \(T\in\R\), put
\begin{equation}\label{coefficients}
         c_-=\frac2\pi B(-T),\qquad c_+=\frac2\pi B(T).
\end{equation}
These are positive. We will prove the affine bound
\begin{equation}\label{line}
          q(x)\le c_- y(x)+c_+(1-y(x)).
\end{equation}
To see its relation to the interval, write
\(\alpha=\arctan T+\pi/2\). Then
\[
 c_- -c_+=-2T,\qquad
 c_- Y(\alpha)+c_+(1-Y(\alpha))=\Phi(Y(\alpha)).
\]
The slope is precisely \(\Phi'(Y(\alpha))\).
We can choose \(T\) so that \(Y(\alpha)=y(x)\), proving
Theorem~\ref{level} once \eqref{line} is established.

\begin{proof}[Proof of \eqref{line}]
A constant choice of the angle on each side would give the
correct flux but need not produce characteristics covering the
entire region near \(z=0\). We modify both initial angles there,
keeping the cancellation exact. Fix \(\varepsilon>0\) and choose
a smooth nondecreasing \(\beta:(0,\infty)\to(0,1]\) tending
to zero at zero and equal to one on \([\varepsilon,\infty)\).
Define \(T_-(z),T_+(z)\) uniquely by
\begin{equation}\label{data}
 B(T_-(z))=\beta(z) B(T),\qquad
 B(T_+(z))=\beta(z) B(-T).
\end{equation}
Apply Lemma~\ref{lem:traceflow} with initial angles
\(\arctan T_\pm(z)\), respectively, and \eqref{field} with
\[
 (v_-,a_-)=(u,x),\qquad (v_+,a_+)=(-u,-x).
\]
Denote the two fields by \(X_\pm\), and their angle tangents
in the interior by \(t_\pm\).

At a regular point of the level, the outward normals for the two
parts are \(\nabla v_\pm/z\). The corresponding normal derivatives
of \(z\) are opposite. By \eqref{data}, the coefficients
\(c_- B(T_-)\) and \(c_+ B(T_+)\) agree. Thus the normal
derivatives of \(z\) cancel in the sum of the fluxes of
\(c_\pm X_\pm\), and so do the terms containing \(v_\pm B/2\)
in \(F\). The sum of the two normal flux densities is
\begin{equation}\label{paired}
          z^2 W(\beta(z)),\qquad
 W(b)=\sum_{\pm} c_\pm
       \big(A(\tau_\pm)-\tau_\pm B(\tau_\pm)\big),
\end{equation}
where \(B(\tau_-)=b B(T)\), \(B(\tau_+)=b B(-T)\).
Here \(W(0)=0\) by continuity, and \(W(1)=1\) by
\eqref{AB}, or directly from
\[
 c_- A(T)+c_+ A(-T)=1.
\]
Moreover,
\[
 W'(b)=-c_- B(T)(\tau_-+\tau_+)\ge0 ,
\]
because \(\tau_-\le T\) and \(\tau_+\le -T\).
The entire flux is therefore nonnegative and has the prescribed
density \(z^2\) whenever \(z\ge\varepsilon\).

We justify the divergence theorem and record the remainder. The
angles on both sides are bounded above by their initial suprema.
The limits following \eqref{AB} imply that \(F\) is bounded and
\(|G|\le C z\), so \(|X_\pm|\le C z\), since
\(|\nabla z|\le|\hess u|\) where \(z>0\). Multiply each field by
the same smooth cutoff in \(z^2/\delta^2\), zero below one and
one above four. On the support of the fields the cut is regular.
Where it meets the exterior boundary the two hypersurfaces are
transverse by the Neumann condition. Thus integration by parts
on each side is justified, using local regular charts on the
support. The exterior boundary contributions are nonnegative by
Proposition~\ref{divbound}. The cutoff derivative is bounded by
\(C/\delta\) and supported where \(\delta\le z\le2\delta\).
Its product with the field tends to zero in \(L^1\) by dominated
convergence. Taking \(\delta\downarrow0\) and using nonnegativity
in \eqref{paired} and \eqref{divest} yields
\begin{align}
 \int_{\{u=x,\ z>0\}} z^2 W(\beta(z))\ds
   &+\tfrac14\sum_{\pm} c_\pm
       \int_{\{v_\pm<a_\pm,\ z>0\}}
               B(t_\pm)\mathcal B_{v_\pm}\dm \notag\\
   &\le c_-y(x)+c_+(1-y(x)).                    \label{remainder}
\end{align}
No assumption on the singular part of the prescribed level is
needed. Dropping the remainder and applying Fatou's lemma as
\(\varepsilon\downarrow0\) proves \eqref{line}.
\end{proof}

\subsection{Strictness near a regular point}

We give a local consequence of \eqref{remainder} that is uniform
under smooth interior convergence. Suppose \(T\) ranges in a fixed
compact interval, and the boundary data in \eqref{data} are used.
For any \(0<d<D_0<\infty\) and bounded \(a\), there are
\(\rho,b_0>0\) such that on either side
\begin{equation}\label{local}
       c_\pm B(t_\pm(v,z))\ge b_0
       \quad\text{if}\quad 0\le a-v\le\rho,\quad d\le z\le D_0
\end{equation}
for all \(\varepsilon<d/2\). Here \(a\) denotes the initial
value for that side. Indeed the initial angles are constant for
initial heights in \([d/2,2D_0]\) and stay in a compact subinterval
of \((-\pi/2,\pi/2)\). For sufficiently short time, the
trajectories from the endpoints \(d/2,2D_0\) still bracket
\([d,D_0]\), and all intermediate angles remain in a compact
subinterval by the characteristic system. This proves \eqref{local}
by strict positivity of \(B\).

\section{Convex domains and rigidity}\label{rigid}

We now prove Theorem~\ref{henrot}. The one-dimensional case follows
from the interval spectrum, so take \(n\ge2\). Rescale to
\(\mu_1(\Omega)=1\).
We can approximate \(\Omega\) by smooth convex domains
\(\Omega_j\) converging in Hausdorff distance of their closures,
and rescale them by factors tending to one so that
\(\mu_1(\Omega_j)=1\). For every fixed index the eigenvalues
converge. We recall the compactness details needed for the equality
statement.

After a translation the domains contain a common ball about
the origin and lie in a fixed larger ball. Smooth convex
approximations can be obtained by mollifying the convex gauge
of \(\Omega\), adding a positive quadratic term tending to zero
and taking the sublevel at one. Their gauges and that of \(\Omega\)
are uniformly Lipschitz, since the common inner radius bounds
each gauge by a fixed multiple of Euclidean length and gauges are
subadditive. Their radial functions, reciprocal to the gauges on
the unit sphere, are uniformly bounded above and below and
uniformly Lipschitz. The radial maps from the unit ball
\(r\omega\mapsto rR_j(\omega)\omega\), where \(R_j\) denotes
the radial function, and their inverses are therefore uniformly
Lipschitz, also on all of \(\R^n\) by the same formulas. Pulling
back, extending from the unit ball and pushing forward gives
uniformly bounded \(H^1\) extension operators into the larger ball.

For the upper semicontinuity of each eigenvalue, restrict smooth
approximations of extensions of a finite-dimensional trial space
to the varying domains, and use convergence of the indicators
almost everywhere. Conversely, extend an orthonormal list of
eigenfunctions through a fixed index from the approximating
domains. The extensions have bounded \(H^1\) norms, so they
admit a subsequence converging weakly in \(H^1\) and strongly in
\(L^2\). Orthonormality passes to the limit on \(\Omega\).
The weak eigenvalue equations pass to the limit by testing with
fixed smooth functions, using strong convergence of their gradients
multiplied by the domain indicators. Density and min--max give
the reverse semicontinuity. This proves the stated convergence
and justifies the rescaling. In particular Theorem~\ref{weighted}
implies \eqref{main}.

Suppose now that \(\mu_k(\Omega)=k^2\) for some \(k\ge2\).
Take first positive eigenfunctions \(u_j\) on \(\Omega_j\)
as in \eqref{norm}. Passing to a subsequence as above and using
interior elliptic regularity gives convergence in \(C^2\) on
compact subsets of \(\Omega\) to a first positive eigenfunction
\(u\). We claim
\begin{equation}\label{rigidH}
 \hess u=-u\, e\otimes e,\qquad e=\nabla u/|\nabla u|,
                      \qquad |\nabla u|>0,
\end{equation}
identifying vectors and covectors in Euclidean coordinates.

Indeed, take any regular point of \(u\). If \eqref{rigidH}
fails there, then \(\mathcal B_u>0\) at the point, because the
difference \(|\hess u|^2-|\nabla z|^2\) is the sum of squares of
all columns other than the first in a frame starting with \(e\).
On a fixed neighborhood the functions \(u_j\) thus have gradients
bounded above and away from zero and \(\mathcal B_{u_j}\) bounded
below by a positive constant, uniformly for large \(j\).

More explicitly, choose a small coordinate box around the point
where one fixed partial derivative stays strictly positive.
On a smaller transverse box, each graph of \(u_j=x\) for \(x\)
in a fixed interval \(J\) around the central value crosses the
box, by convergence and monotonicity in that direction. Thus
\(p_j(x)\) is bounded below there by a positive constant, using
the area of the transverse box and the gradient bound. On the
middle half of \(J\), \(y_j(x)\) stays in a compact subinterval
of \((0,1)\), so the parameter \(T\) of the tangent line stays
bounded. For each such \(x\) a strip \(x-\eta<u_j<x\) in the
box has uniformly positive volume for a fixed sufficiently small
\(\eta>0\), by the upper bound on the gradient. Choose
\(\eta\le\rho\) as in \eqref{local}, also small enough that
\([x-\eta,x]\subset J\). Retain this strip in the remainder of
\eqref{remainder} and take \(\varepsilon\downarrow0\).
It follows that \(q_j(x)\le\Phi(y_j(x))-\delta_0\)
with \(\delta_0>0\) independent of \(j,x\) there.
Since \(p_j\) is bounded below, this gives a uniform positive
gap in \eqref{D} on a \(y\)-interval of uniformly positive
length. Now \eqref{strictgap} contradicts
\(\mu_k(\Omega_j)\to k^2\), proving \eqref{rigidH}.

The regular set is dense by interior analyticity and
nonconstancy. On it \eqref{rigidH} implies \(\nabla e=0\), so
on an open ball the function is a sinusoid of one coordinate.
By analyticity and connectedness, after a rigid motion,
\(u(x)=a\cos x_1\) throughout \(\Omega\), with \(a\ne0\).
It remains to extract the domain from its weak Neumann equation.
Let \(\Sigma\) be the projection onto the remaining coordinates.
By convexity the fibers over \(y\in\Sigma\) are intervals
\((l(y),r(y))\) with continuous endpoints, since \(l\) is convex
and \(r\) concave. Testing with
\(\varphi(x_1)\psi(y)\), \(\psi\in C_c^\infty(\Sigma)\), and
integrating in \(x_1\) gives
\[
     \sin(r(y))\varphi(r(y))-\sin(l(y))\varphi(l(y))=0
\]
for every \(y\in\Sigma\) by continuity. Taking \(\varphi=1\)
and \(\varphi(x_1)=x_1\) shows both endpoints belong to
\(\pi\mathbb Z\). Each is constant on the connected projection.
The length is therefore a positive multiple of \(\pi\), and
\(\mu_1=1\) forces the length to be exactly \(\pi\).
By the product spectrum, \(\mu_k=k^2\) now holds precisely
when \(\mu_1(\Sigma)\ge k^2\). Rescaling proves both directions
of Theorem~\ref{henrot}.

\section{The sharp comparison on compact metric measure spaces}
\label{sec:metric}

The differential input for the upper bound is a first-order
estimate for the heat flow. This permits us to extend the result
to spaces with singularities, including the Alexandrov spaces
considered by Liu \cite[Section 4.3]{Liu}.

\begin{theorem}\label{metric}
Let \((X,d,m)\) be a compact \(\mathrm{RCD}(0,\infty)\)
space with more than one point and \(m\) of full support.
For the eigenvalues of the nonnegative Laplacian associated
with its Cheeger energy, counted as in Theorem~\ref{weighted},
\[
                      \mu_k\le k^2\mu_1\qquad(k\ge1).
\]
In particular this holds on compact finite-dimensional Alexandrov
spaces of nonnegative curvature with Hausdorff measure.
\end{theorem}

\subsection{Weak gradient estimates}

We use the Riemannian curvature-dimension condition with lower
Ricci bound zero and no finite dimension bound. We recall the
properties needed from its first-order calculus
\cite{AGSmetric,DMSmetric,Savmetric}. The energy form is
\(\int_X\Gamma(f,g)\dm\), where
\(\Gamma(f)=\Gamma(f,f)=|\nabla f|^2\) uses the minimal weak
upper gradient. The bilinear form \(\Gamma\) satisfies the
pointwise Cauchy--Schwarz inequality and the product and chain
rules for bounded Sobolev functions. We write \(P_t\) for the
symmetric heat semigroup, with nonpositive generator \(\Lop\).
It preserves constants. Compactness and full support give a
positive uniform lower bound on the measures of balls of any
fixed positive radius by a finite covering. Thus \(P_t\) maps
\(L^2\) boundedly into \(L^\infty\), and \(L^\infty\) boundedly
into Lipschitz functions for \(t>0\)
\cite[Proposition 2.4 and (22)]{DMSmetric}.
In particular \(P_t=P_{t/2}P_{t/2}\) is compact by
Arzelà--Ascoli, and the eigenfunctions are Lipschitz.
The zero eigenspace consists of constants by the
Sobolev-to-Lipschitz property. The Alexandrov assertion uses
Petrunin's curvature-dimension theorem and quadraticity of the
energy on Alexandrov spaces \cite{Petmetric,Alexmetric}.

Rescale the distance and normalize a first eigenfunction \(u\) as in \eqref{norm}
and set \(z=\sqrt{\Gamma(u)}\), a bounded function. The gradient
estimate of Savaré \cite[Corollary 3.5]{Savmetric} gives
\[
              e^{-t}z=\sqrt{\Gamma(P_tu)}\le P_tz .
\]
The spectral theorem puts \(z\) in the form domain, since
its energy is
\[
 \lim_{t\downarrow0}\frac1t\int_X z(z-P_tz)\dm
                         \le\int_X z^2\dm .
\]
Pairing the same estimate with any nonnegative Sobolev function
\(\eta\) and passing to the limit gives
\begin{equation}\label{weakzmetric}
             \int_X\Gamma(z,\eta)\dm\le\int_X z\eta\dm .
\end{equation}
This replaces the Bochner computation and the sign of the
exterior boundary term at the same time.

\subsection{Pushforward measures and the weak level estimate}

Write \(\rho=u_\# m\). We allow a singular part of \(\rho\).
Testing the eigenfunction equation against smooth functions
of \(u\) gives in distributions on the entire real line
\[
               \frac{\mathrm d}{\mathrm dx}\, u_\#(z^2m)
                       =-x\rho .
\]
Consequently \(u_\#(z^2m)=p(x)\dd x\), where
\(p(x)=\int_{(x,\infty)}s\dd\rho(s)\). Indeed both measures
have this derivative and compact support since \(\int u\dm=0\).
The function \(p\) has bounded variation and is positive on
\(I=(\min u,\max u)\), by considering the tail of the appropriate
sign. Set
\[
 y(x)=\int_{-\infty}^x p(s)\dd s,\qquad
 u_\#(z^3m)=q(x)\dd x,\qquad
 \rho=r(x)\dd x+\rho_s,\quad \rho_s\perp\dd x .
\]
The measure \(u_\#(z^3m)\) is absolutely continuous since \(z\) is bounded.
Hölder's inequality on preimages of intervals, followed by
Lebesgue differentiation, gives \(p^3\le rq^2\) almost everywhere.

We prove \(q(x)\le\Phi(y(x))\) for almost every \(x\in I\).
Use the same two choices of \((v,a)\), coefficients and initial
data as in \eqref{coefficients} and \eqref{data}. For either
choice put \(J=\Gamma(v,z)\) and
\[
                 L=F z^2+G J,\qquad
                 R=F J+G\Gamma(z),
\]
where \(F,G\) are given by \eqref{field}. Let \(\chi=\chi(z)\)
be a smooth cutoff between zero and one, zero for \(z\le\delta\),
one for \(z\ge2\delta\), with \(|\chi'|\le C/\delta\).
Take \(\eta(v)\) equal to one up to \(a-h\), decreasing linearly
to zero on \([a-h,a]\) and zero thereafter, with \(h>0\).
Test the eigenfunction equation for \(v\) with \(\eta\chi F\)
and \eqref{weakzmetric} with \(-\eta\chi G\ge0\).
These are admissible by the cutoffs and the Sobolev chain rule,
extending the products by zero where the field is undefined.
Adding the resulting relations gives
\begin{align*}
 -\int_X\eta'\chi L\dm
 &\le\int_X\eta\chi\big[
 z^2F_v-vF-zG+(F_z+G_v)J+G_z\Gamma(z)\big]\dm\\
 &\quad+\int_X\eta\chi' R\dm
 \ \le\int_X\eta z^2\dm+o_{\delta\downarrow0}(1).
\end{align*}
Indeed \(J^2\le z^2\Gamma(z)\) and \(G_z\le0\), so the bracket
is bounded by the first five terms of \eqref{expand} with
\(H=J/z\), hence by \(z^2\). The error is uniform in \(h\).
Since \(F\) is bounded and \(G=O(z)\), its absolute value is
bounded by a constant times
\[
 \int_{\{\delta<z<2\delta\}}
                  \big(\sqrt{\Gamma(z)}+\Gamma(z)\big)\dm ,
\]
which tends to zero. The two corners of \(\eta\) cause no
ambiguity since \(v_\#(z^2m)\) is absolutely continuous.

We explain why the two one-sided averages on the left have
matching traces. First keep \(\delta,\varepsilon,T\) fixed
and send \(h\) to zero. On the strip \(a-h<v<a\) we may
replace \(F(v,z),G(v,z)\) by \(F(a,z),G(a,z)\).
The derivatives on the truncated range are bounded for fixed
\(a\), so after division by \(h\) the error is controlled by
a constant times the integral of \(z^2+|J|\) on that strip,
which tends to zero. At the trace, \(F(a,z)\) is affine in \(a\)
and \(G(a,z)\) is independent of \(a\), by \eqref{data}.
The measures in these averages are thus fixed pushforwards
under \(u\) of bounded functions of \(z\) times \(z^2m\)
or \(\Gamma(u,z)m\), with scalar coefficients depending on \(x\).
All are absolutely continuous, since \(\Gamma(u,z)=0\)
where \(z=0\).
Lebesgue differentiation from either side gives their densities
at almost every \(x\). Thus the same cancellation as in
\eqref{paired} applies. In the weighted sum the left side
is the density at \(x\) of
\[
                   u_\#\big(\chi(z)W(\beta(z))z^3m\big).
\]
The right side is bounded by \(c_-y(x)+c_+(1-y(x))+o(1)\).
Take sequences of cutoffs increasing to one on \(z>0\) as
\(\delta,\varepsilon\downarrow0\), and use rational \(T\)
to have a common set of full measure. The densities increase
almost everywhere to \(q\), by \(0\le W\le1\), monotonicity
and uniqueness of Radon--Nikodym derivatives. This proves
\eqref{line} almost everywhere for all \(T\) by continuity.
The tangent comparison now yields the claimed bound, and
\eqref{D} follows.

\subsection{The adjoint with a singular part}

Use \eqref{modes} and the same trial functions \(f(u)+b\).
Write \(l=h\circ y\), extended by constants beyond the ends
of \(I\). It is absolutely continuous on the range of \(u\),
with \(l'=p h'(y)\) almost everywhere on \(I\). Define \(w\)
by the earlier formula on the absolutely continuous part of
\(\rho\), and by \(w=xl\) on a Lebesgue null set carrying
\(\rho_s\). Then on the real line
\[
           w\dd\rho=-\mathrm d(pl),\qquad
           \mathrm d(xp)=p\dd x-x^2\dd\rho .
\]
Here \(p\) vanishes outside \(\overline I\), and the measure
derivatives include any endpoint jumps. The first identity
gives \(\int w(f+b)\dd\rho=\int_0^1 h^2\dd y\).
For the second moment use the other identity to obtain
\begin{align*}
 \int w^2\dd\rho
 &=\int x^2l^2\dd\rho-\int xp(l^2)'\dd x
             +\int_I \frac{p^4}{r}h'(y)^2\dd x\\
 &=\int_0^1 \big(h^2+D(h')^2\big)\dd y .
\end{align*}
The last term is finite by \eqref{D} and \eqref{forms}.
These are precisely the two identities in \eqref{adj} with
\(\rho\) in place of \(r\dd x\). The chain rule gives
\(\int_X\Gamma(f(u))\dm=\int_0^1 h^2\dd y\).
The same min--max argument proves Theorem~\ref{metric}.

\section{Stability uniform in the index}\label{unif}
We continue in the setting of Theorem~\ref{metric}, with
\(m(X)=1\) and \(\mu_1=1\). Write \(\ell=\dd t/\pi\) on
\([0,\pi]\), and use \(\|\cdot\|_2\) for the norm in \(L^2(m)\).
The following estimates have no dependence on the dimension or on
an upper bound for the index. We use \(C\) for absolute constants.

\begin{theorem}\label{pinch}
For any real first eigenfunction \(u\) of norm one, put
\(z=\sqrt{\Gamma(u)}\). For any \(k\ge2\) set
\[
       \delta=1-\mu_k/k^2,\qquad
       T=Y^{-1}(y(u)),\qquad
       D_0=\frac{z}{\sin T},
\]
with the quotient set to zero at \(T=0,\pi\). Then
\begin{equation}\label{uniforme}
 \|D_0-\sqrt2\|_2+\|u+\sqrt2\cos T\|_2
      +\|z-\sqrt2\sin T\|_2\le C\delta^{1/10}.
\end{equation}
The measure \(D_0^2m/2\) has image \(\ell\) under \(T\).
In particular \(T_\#m\) is within \(C\delta^{1/10}\) of \(\ell\)
in total variation.
\end{theorem}

Thus the joint distribution of a first eigenfunction and its
gradient length is controlled by one higher eigenvalue. For
comparison, Fathi, Gentil and Serres \cite{FGS} obtain stability
of the law of a first eigenfunction when the spectral gap is
close to its curvature-dimension lower bound in positive curvature.
Here the comparison law for \(u\) is the arcsine law on
\([-\sqrt2,\sqrt2]\). The next section treats Lipschitz functions
other than \(u\).

\subsection{A phase estimate}
There are two difficulties with the gap estimate \eqref{strictgap}.
It gives no control as \(k\) tends to infinity, and for any fixed
\(k\) it sees a loss in \(D\) poorly near zeros of the derivative of
the last mode. We obtain a uniform bound by following the zeros of
a single solution of an ordinary differential equation.

Write
\[
  \begin{aligned}
    \omega(t)&=\Phi(Y(t))=\tfrac2\pi\sin^2t,&
    x(t)&=y^{-1}(Y(t)),\\
    Q(t)&=q(x(t)),&
    B_*(t)&=1-D(Y(t))/\omega(t)^2.
  \end{aligned}
\]
Here and below inverse functions in these formulas are taken on
the interiors, with limits at the ends. On compact interior
intervals the change between \(x\) and \(t\) is bi-Lipschitz
since \(p\) is locally bounded below there. We have
\(0\le B_*\le1\) and \(1-Q/\omega\le B_*\) almost everywhere
by \(D\le q^2\le\Phi^2\).

\begin{lemma}\label{phaselemma}
For \(k\ge2\) one has \(\int_0^\pi B_*(t)\dd t\le C\delta^{1/5}\).
\end{lemma}
\begin{proof}
We may suppose \(\delta<1/4\), and put \(s=\sqrt{\mu_k}\), so
\(s\ge\sqrt3\). For a piecewise Lipschitz continuous function
\(v\) vanishing at the ends put \(h(Y(t))=v(t)/\sin t\).
We use only functions for which this quotient is absolutely
continuous up to the ends and is smooth near them. The adjoint
identities \eqref{adj} apply to these functions by the same
integration by parts. With \(c(t)=\cot t\), the two quadratic
forms in those identities are
\begin{equation}\label{phaseforms}
  \tfrac2\pi\int_0^\pi v^2\dd t,\qquad
  \tfrac2\pi\int_0^\pi
     \big((v')^2-B_*(v'-cv)^2\big)\dd t .
\end{equation}
Indeed the boundary term from differentiating \(cv^2\) vanishes.
Consequently, on any \(k\)-dimensional trial space of these functions,
the maximum of the second form divided by the first is at least
\(\mu_k\). This follows by integrating \(h\) to form \(f\) as in
\eqref{trial} and adjoining the constants.

Choose \(B\) equal to \(B_*/2\) on a compact interior interval
and zero elsewhere. The same lower bound for the maximum holds
with \(B\) in place of \(B_*\). For \(b=B/(1-B)\) solve
\begin{equation}\label{odeshoot}
 v'=p_1+b(p_1-cv),\qquad
 p_1'=-s^2v+bc(p_1-cv),\qquad (v(0),p_1(0))=(0,1).
\end{equation}
The coefficients are bounded and measurable, and the solution
never vanishes as a vector. Write \((sv,p_1)\) in polar coordinates
with angle \(\varphi\) measured from the positive \(p_1\)-axis,
starting at zero. Thus
\begin{equation}\label{prufer}
     \varphi'=s(1+b F^2),\qquad
     F=\cos\varphi-\tfrac{c}{s}\sin\varphi .
\end{equation}
We claim that \(\varphi(\pi)\le k\pi\). If \(\varphi(\pi)>k\pi\),
this strict inequality persists for a slightly smaller
\(s'>0\), by continuous dependence. Cut its solution \(v\) at
the first \(k\) successive positive zeros and extend the pieces
by zero. Their span is admissible in \eqref{phaseforms}, since
the equation is the sine equation near the endpoints. On each
piece the identity
\[
 (vp_1)'=(v')^2-B(v'-cv)^2-(s')^2v^2
\]
gives quotient \((s')^2<\mu_k\), a contradiction. Integrating
\eqref{prufer} gives \(\int b F^2\dd t\le\pi(k/s-1)\le C\delta\).

We estimate the length of the set \(|F|\le a\) for \(0<a<1\).
Let \(\psi\) be the continuous argument of
\(\cos t+\mathrm i s\sin t\) starting at zero, and put
\[
 H=\sin\psi=\frac{s\sin t}{\sqrt{\cos^2t+s^2\sin^2t}},
 \qquad g=\varphi-\psi .
\]
Then \(|F|=|\sin g|/H\), and
\[
 g'\ge s-\psi'=s(1-s^{-2})H^2 .
\]
The two end intervals where \(H<\sqrt a/2\) have total length
at most \(C\sqrt a/s\). Elsewhere, on the set in question we
also have \(H\ge|\sin g|/a\). Changing variables to \(g\), which
increases from \(0\) to at most \(k\pi\), bounds the remaining
length by
\[
 \frac{Ck}{s}\int_0^\pi
    \min\{a^{-1},a^2/\sin^2 r\}\dd r\le C\sqrt a .
\]
For the last inequality split at distances \(a^{3/2}\) from
the endpoints. Since \(0\le b\le1\), we obtain
\(\int b\dd t\le C(\sqrt a+\delta/a^2)\).
Take \(a=\delta^{2/5}\), or let \(a\downarrow0\) for zero
deficit. Exhausting \((0,\pi)\) proves the lemma.
\end{proof}

\subsection{Recovering the first eigenfunction}
The estimate on \(Q\) controls both the direction of the gradient
of \(z\) and the relation between \(z\) and \(u\). We write
squared lengths of linear combinations of gradients using the
bilinear form \(\Gamma\).

\begin{proof}[Proof of Theorem~\ref{pinch}]
Since \(T_\#(z^2m)=\omega(t)\dd t\), the measure
\(\widetilde m=D_0^2m/2\) has image \(\ell\).
We may take \(z=0\) almost everywhere on the two end levels.
Factors \(z\cot T\) and \(\cot T\,\nabla u\) there are set to
zero. On testing the equation for \(u\) with \(z\phi(u)\)
we find, as measures on the real line,
\[
       \mathrm dq=u_\#\big((\Gamma(u,z)-uz)m\big).
\]
The right side is absolutely continuous since its integrand
vanishes where \(z=0\), and \(u_\#(z^2m)=p\dd x\).
Consequently \(Q\) is locally absolutely continuous with
\(\mathrm dQ=T_\#((\Gamma(u,z)-uz)m)\) on \((0,\pi)\).
We use its continuous representative, so \(0\le Q\le\omega\)
everywhere there. In particular \(Q\cot t\) tends to zero
at both ends. Also
\(\int z^2\cot^2 T\dm=\int_0^\pi\omega\cot^2t\dd t=1\).
Using \(\int\Gamma(z)\dm\le1\), we obtain
\begin{align}
 &\int_X\left(|\nabla z-\cot T\,\nabla u|^2+
                      (u+z\cot T)^2\right)\dm\notag\\
 &\quad\le 4-2\int_0^\pi\cot t\dd Q(t)
 =\frac4\pi\int_0^\pi(1-Q/\omega)\dd t
 \le C\delta^{1/5}.                                      \label{squares}
\end{align}
The first integral against \(\mathrm dQ\) is absolutely convergent
by Cauchy--Schwarz, so the integration by parts is valid.

Put \(R=(u^2+z^2)^{1/2}\). In \(R\nabla R\) write
\[
 u\nabla u+z\nabla z
     =(u+z\cot T)\nabla u+z(\nabla z-\cot T\,\nabla u).
\]
Since \(z\le R\), \eqref{squares} gives
\(\int\Gamma(R)\dm\le C\delta^{1/5}\), with locality on \(R=0\).
The Poincaré inequality, \(R\ge0\) and \(\int R^2\dm=2\) imply
\(\|R-\sqrt2\|_2\le C\delta^{1/10}\).
The reverse triangle inequality for the vectors
\((u,z)\) and \((-D_0\cos T,D_0\sin T)\)
now gives \(|R-D_0|\le |u+z\cot T|\).
This proves \eqref{uniforme}. Finally
\[
  \int_X |1-D_0^2/2|\dm\le C\delta^{1/10},
\]
which proves the assertion on total variation.
\end{proof}

For a family with nonconstant weight the left side of
\eqref{squares} can be calculated exactly. Take \(0<a<1\),
\(b=\sqrt{1-a^2}\), \(0<s<\pi/a\) and
\(\dm=e^{2bs}\dd s/Z\) with \(Z\) the normalizing constant.
The first positive Neumann eigenfunction is
\[
 u(s)=-\sqrt{2Za/\pi}\,e^{-bs}
                       \big(a\cos(as)+b\sin(as)\big).
\]
Indeed conjugating by \(e^{bs}\) gives the constant potential
\(b^2\) with boundary conditions \(v'=bv\) at both ends,
so \(\mu_j=b^2+j^2a^2\) for \(j\ge1\).
Here \(z=u'=\sqrt{2Za/\pi}\,e^{-bs}\sin(as)\),
\(T=as\) and \(Q=a\omega\). Both sides of the first inequality
in \eqref{squares} are \(4(1-a)\).
Since \(\delta=(1-a^2)(1-k^{-2})\), even for a fixed index
the bound on \(\|u+z\cot T\|_2\) cannot have exponent greater
than \(1/2\). We do not claim optimal exponents in
Theorem~\ref{pinch} or in the concentration estimate.

\subsection{The interval coordinate in the equality case}
The example of the flat quotient after Theorem~\ref{weighted}
shows why an interval coordinate is more general than a product
decomposition. The part of the spectrum transverse to that
coordinate gives the precise additional condition for equality.

\begin{corollary}\label{eqm}
For \(k\ge2\) one has \(\mu_k=k^2\) if and only if there exists
a \(1\)-Lipschitz map \(T:X\to[0,\pi]\) with \(T_\#m=\ell\)
such that
\begin{equation}\label{transverse}
     \int_X\Gamma(v)\dm\ge k^2\int_X v^2\dm
     \qquad\text{whenever }\quad \mathbb E_m[v\mid T]=0
\end{equation}
for functions in the form domain. In this case the eigenvalues
below \(k^2\) are \(j^2\), \(0\le j<k\), each simple.
The functions \(\cos(jT)\) are eigenfunctions for all \(j\ge0\).
\end{corollary}
\begin{proof}
Suppose first that \(\mu_k=k^2\). Theorem~\ref{pinch} gives
\(u=-\sqrt2\cos T\), \(z=\sqrt2\sin T\) and \(T_\#m=\ell\).
The coordinate \(T\) is continuous and, truncated to
\([\eta,\pi-\eta]\), has gradient length at most one by the
chain rule for the inverse cosine. Sobolev-to-Lipschitz and
uniform convergence give the stated Lipschitz bound.

Conversely, for any \(1\)-Lipschitz \(T\) with uniform image,
\(u=-\sqrt2\cos T\) has mean zero, norm one and energy at most
one. As \(\mu_1=1\), it is an eigenfunction and
\(\Gamma(T)=1\) almost everywhere. In either direction,
\(\Gamma(u)=2-u^2\). For polynomials \(P\) we have
\[
      \Lop P(u)=(2-u^2)P''(u)-uP'(u).
\]
Applying this to the Chebyshev polynomials in \(-u/\sqrt2\)
shows that the cosines have the claimed eigenvalues.
They form a complete orthogonal basis of the subspace of
functions of \(T\). Its orthogonal complement reduces the
Laplacian. The first \(k\) cosines, starting with the constant,
already have eigenvalues below \(k^2\), and the next has
eigenvalue \(k^2\). Hence equality at index \(k\) is equivalent
to \eqref{transverse}, with the asserted multiplicities.
\end{proof}

\section{Concentration at high indices}\label{concentration}
Equality at a single index permits directions transverse to the
interval. If an index tends to infinity and the ratio approaches
the upper bound, every real \(1\)-Lipschitz function must be well
approximated by a \(1\)-Lipschitz function of the same interval
coordinate. We make this statement quantitative. For background
on analysis under convergence in concentration see Gigli and
Vincini \cite{GV}. Our hypothesis is a single spectral inequality
on each space.

\begin{theorem}\label{concth}
In the normalization of Theorem~\ref{pinch} there is a
\(1\)-Lipschitz map \(S:X\to[0,\pi]\) with
\[
   W_1(S_\#m,\ell)+\|T-S\|_{L^1(m)}\le C\delta^{1/20}.
\]
Here \(W_1\) denotes the transportation distance for the ordinary
distance cost. Moreover, for real-valued functions,
\begin{equation}\label{concest}
 \sup_{\operatorname{Lip}(f)\le1}
    \ \inf_{\operatorname{Lip}(F)\le1}
     \|f-F(S)\|_2
       \le C\big(\delta^{1/30}+k^{-1/2}\big)^{1/4},
\end{equation}
where \(f\) is defined on \(X\) and \(F\) on \([0,\pi]\).
\end{theorem}

In particular, suppose \(X\) is fixed and
\(\limsup_{k\to\infty}\mu_k/k^2=1\). Use a fixed first
eigenfunction, so \(T\) is independent of \(k\).
Along a subsequence \(\delta\to0\), so \(T_\#m=\ell\) and \(T\)
is \(1\)-Lipschitz by uniformity in \eqref{uniforme} and the first
part of the proof of Corollary~\ref{eqm}.
Every \(1\)-Lipschitz function is then a \(1\)-Lipschitz function
of \(T\). Indeed \(\|S-T\|_2\to0\) by boundedness, and the
approximating functions \(F\) admit a uniformly convergent
subsequence by their Lipschitz bounds and bounded \(L^2(\ell)\)
norms. The identity holds everywhere by full support.
Taking distance functions shows \(d(x,y)\le|T(x)-T(y)|\)
for every \(x,y\). We have proved the following rigidity result.

\begin{corollary}\label{asymprigid}
Among nontrivial compact \(\mathrm{RCD}(0,\infty)\) spaces with full support,
\[
               \limsup_{k\to\infty}\frac{\mu_k}{k^2\mu_1}=1
\]
holds precisely for intervals with a constant multiple of length
measure, up to measure-preserving isometry.
\end{corollary}

\subsection{A Lipschitz approximation}
We first give an estimate for passing from a Sobolev coordinate to
a Lipschitz one. The use of short ranges of transport distances
lets us work with the ordinary distance cost while applying only
quadratic optimal transport on the space.

\begin{lemma}\label{approx}
If \(0\le U\le\pi\) is in the form domain and
\(e=(\sqrt{\Gamma(U)}-1)_+\), then some \(1\)-Lipschitz
\(S:X\to[0,\pi]\) satisfies
\[
                     \|U-S\|_{L^1(m)}\le C\|e\|_2^{2/3}.
\]
\end{lemma}
\begin{proof}
By separation in \(L^1(m)\) and Kantorovich--Rubinstein duality,
the distance to the convex set of real \(1\)-Lipschitz functions
is the supremum of
\[
      \int_X U h\dm-W_1(h_+m,h_-m),\qquad
      |h|\le1,\qquad\int_X h\dm=0.
\]
Indeed, the support function of that set is infinite for nonzero
mean and is the transport cost for zero mean, with the same
definition for finite measures of equal mass. Truncation to
\([0,\pi]\) decreases the distance, so the infimum is attained
by compactness.

Take an optimal plan for this cost. Pairs at distance greater
than \(\pi\) contribute at most zero to the difference. Split
the others into at most \(C/a\) ranges of width at most \(a\),
where \(0<a\le1\). For the subplan in a range \([d_0,d_0+a]\)
of mass \(M>0\), transport its marginals instead along a quadratic
optimal geodesic plan of mass \(M\) with all intermediate densities
at most one. This is the bounded interpolation estimate at zero
curvature \cite[Proposition 3.3 and Lemma 5.2]{AGSmetric},
applied after normalization, since the two marginals are dominated
by \(m\). Its integrated squared speed is at most
\(M(d_0+a)^2\), by comparison with the original subplan.
The weak upper gradient inequality along this plan and
Cauchy--Schwarz therefore bound the integral of \(U\) against
the difference of the marginals by
\[
                  M(d_0+a)+(\pi+1)\sqrt M\,\|e\|_2.
\]
The original cost on the range is at least \(Md_0\). Summing
and using \(\sum\sqrt M\le C/\sqrt a\) gives the upper bound
\(a+C\|e\|_2/\sqrt a\). Optimizing proves the estimate, including
the limit case \(\|e\|_2=0\), with the trivial bound \(\pi\)
when \(\|e\|_2\ge1\).
\end{proof}

Put \(\epsilon=\delta^{1/10}\) and retain
\(\widetilde m=D_0^2m/2\). For \(0<t<\pi\) let
\[
    P(t)=p(x(t)),\qquad P_0(t)=\tfrac{\sqrt2}\pi\sin t.
\]
From the formula for \(p\), Theorem~\ref{pinch} gives
\begin{equation}\label{ptail}
  |P(t)-P_0(t)|=
  \left|\int_{\{T>t\}}u\dm-
  \int_{\{T>t\}}(-\sqrt2\cos T)\dd\widetilde m\right|
     \le C\epsilon.
\end{equation}
On every compact interior range of \(T\) we have
\begin{equation}\label{gradT}
   \sqrt{\Gamma(T)}
     =\frac{p(u)}{\omega(T)}z
     =\frac{P(T)}{P_0(T)}\frac{D_0}{\sqrt2}.
\end{equation}
This means the identity for a truncation outside the range.
It follows from the chain rule since \(u_\#(z^2m)\) is
absolutely continuous.

For small positive \(\epsilon\), truncate \(T\) to the interval
\([\sqrt\epsilon,\pi-\sqrt\epsilon]\) and divide by
\(1+C_0\sqrt\epsilon\) for a sufficiently large absolute \(C_0\).
By \eqref{ptail} and \eqref{gradT}, the resulting function \(U\)
has gradient length at most \(D_0/\sqrt2\) almost everywhere.
Lemma~\ref{approx} produces \(S\) with
\(\|S-T\|_{L^1(m)}\le C\sqrt\epsilon\). The first estimate of
Theorem~\ref{concth} now follows from the total variation estimate
and the bounded diameter of the interval. For \(\epsilon=0\)
take \(S=T\), and for \(\epsilon\) bounded away from zero
the asserted estimates follow from boundedness and Poincaré.

\subsection{Variation of conditional averages}
For a \(1\)-Lipschitz function \(f\), \(|f|\le1\), take the
conditional average
\[
     F(t)=\mathbb E_{\widetilde m}[f\mid T=t].
\]
In particular \(T_\#(fz^2m)=F\omega\dd t\). We need a bound
on the variation of \(F\) even on intervals much shorter than
\(\epsilon\).

\begin{lemma}\label{condmean}
There is a \(1\)-Lipschitz function \(G:[0,\pi]\to[-1,1]\)
such that, almost everywhere,
\[
                   |F(t)-G(t)|\le C\epsilon/\sin t .
\]
\end{lemma}
\begin{proof}
Use the definition of \(F\) and test the equation for \(u\) with \(f\phi(u)\) to obtain
\[
  \begin{aligned}
  u_\#(fz^2m)&=p(x)F(Y^{-1}(y(x)))\dd x,\\
  \frac{\mathrm d}{\mathrm dx}u_\#(fz^2m)
    &=u_\#((\Gamma(f,u)-fu)m).
  \end{aligned}
\]
The second identity is distributional.
Changing variables between \(x\) and \(t\) therefore gives
\[
               \mathrm d(PF)=T_\#((\Gamma(f,u)-fu)m)
\]
in the open interval. This is an identity of measures for a
function of bounded variation, obtained also by testing with
compactly supported Lipschitz functions in the \(t\) coordinate.
Let \(h=\Gamma(f,u)/z\) on \(z>0\) and zero otherwise.
Then \(|h|\le1\). Put \(H(t)=\mathbb E_{\widetilde m}[h\mid T=t]\).
Replacing \(u,z\) by \(-\sqrt2\cos T,\sqrt2\sin T\) and \(m\)
by \(\widetilde m\) gives
\[
        \mathrm d(PF)=(P_0'F+P_0 H)\dd t+\mathrm dE,\qquad
                  |E|((0,\pi))\le C\epsilon
\]
by Theorem~\ref{pinch}. With \(R_1=PF/P_0\) this reads
\[
   \mathrm dR_1=H\dd t+\frac{P_0'}{P_0}(F-R_1)\dd t+
                                   \frac{\mathrm dE}{P_0}.
\]
Now \(|F-R_1|\le C\epsilon/\sin t\) by \eqref{ptail}.
Integrate from \(\pi/2\) to \(t\), using a one-sided representative
of \(R_1\) at the initial point. The last two terms contribute
at most \(C\epsilon/\sin t\) in absolute value, using
\(\int_t^{\pi/2}(\sin r)^{-2}\dd r=\cot t\) on the left half
and the reflected bound on the right. Clipping
\(R_1(\pi/2)+\int_{\pi/2}^t H(r)\dd r\) to \([-1,1]\) gives
the desired \(G\).
\end{proof}

\subsection{Counting a second family of test functions}
We prove \eqref{concest}. The idea is to count short disjoint
intervals on which multiplication by \(f\) gives a second
independent test function. Each such interval costs an additional
eigenvalue below \(\mu_k\).

\begin{proof}[Proof of \eqref{concest}]
First take \(f\) as in Lemma~\ref{condmean}, and put
\[
 F_2(t)=\mathbb E_{\widetilde m}[f^2\mid T=t],\quad
 V(t)=F_2(t)-F(t)^2,\quad
 \alpha=\epsilon^{1/3}+k^{-1/2}.
\]
It suffices to consider \(\alpha\) smaller than a fixed positive
constant. Starting at \(\alpha\), partition
\([\alpha,\pi-\alpha]\) into intervals of length
\[
                      L=(1+A\alpha)\pi/k
\]
and a final remainder shorter than \(L\). The absolute constant
\(A\) will be chosen large, and we assume \(A\alpha\le1\).
Discard a full interval \(J\) if
\[
           |m-\widetilde m|(\{T\in J\})>\alpha^2 L .
\]
We may use closed intervals since each point belongs to at most
two. The discarded intervals have total length at most
\(C\epsilon/\alpha^2\le C\alpha\). On every remaining interval
the essential oscillations of \(F,F_2,V\) are bounded by
\(C(L+\epsilon/\alpha)\le C\alpha^2\), using
Lemma~\ref{condmean} also for \(f^2/2\).

For \(J=[t_0,t_0+L]\) remaining, let
\(\phi(t)=\sin(\pi(t-t_0)/L)\) on \(J\) and zero elsewhere.
Use the function \(\phi(T)\) on every such interval. If the
average of \(V\) on \(J\) is at least \(\alpha\), use also
\(f\phi(T)\). In that case the matrix
\[
            M(t)=\begin{pmatrix}1&F(t)\\F(t)&F_2(t)\end{pmatrix}
\]
has determinant at least \(\alpha/2\) almost everywhere on \(J\)
and trace at most two. Write \(w=(a,b)^{\mathsf T}\), taking
\(b=0\) on intervals with only one test function. For
\(B_J\) the mean of \(w^{\mathsf T}M(t)w\) on \(J\) we have
\[
 B_J\ge \tfrac14\alpha |w|^2,\qquad
       |w^{\mathsf T}M(t)w-B_J|\le C\alpha B_J .
\]
For \(v=(a+bf)\phi(T)\) this gives
\begin{align*}
   \int_X v^2\dm &\ge (1-C\alpha)B_J L/(2\pi),\\
   \int_X (a+bf)^2\Gamma(\phi(T))\dm
       &\le (1+C\alpha)B_J\frac{L}{2\pi}
                              \left(\frac{\pi}{L}\right)^2.
\end{align*}
Indeed replacing \(m\) by \(\widetilde m\) in the first integral
costs at most \(2\alpha^2 L|w|^2\). In the second,
\eqref{gradT} gives exactly the integral of
\((\phi')^2(P/P_0)^2 w^{\mathsf T}Mw\) against \(\ell\)
on \(J\), with \(P/P_0=1+O(\epsilon/\alpha)\).
Endpoint levels cause no extra energy by locality.

The other term of the product rule has \(L^2\) norm at most
\(C|b|\sqrt L\) since \(\Gamma(f)\le1\) and
\(m(T\in J)\le L/\pi+\alpha^2 L\). Therefore for nonzero \(w\)
\[
 \left(\frac{\int_X\Gamma(v)\dm}{\int_Xv^2\dm}\right)^{1/2}
   \le(1+C\alpha)\frac{\pi}{L}+C\alpha^{-1/2}
   \le(1+C'\alpha)\frac{\pi}{L}.
\]
Here \(L\le 2\pi\alpha^2\), and \(C'\) is independent of \(A\).
Choose \(A>C'+2\). For all sufficiently small \(\alpha\) the
last bound is strictly below \(k\sqrt{1-\delta}\), since
\(\delta=\epsilon^{10}\le\alpha^{30}\).

The test spaces on different intervals are orthogonal in mass
and energy. Together they have dimension at most \(k\), since
\(\mu_k=k^2(1-\delta)\) and indexing begins at zero.
At least \(k(1-C\alpha)\) intervals remain, so at most
\(C\alpha k\) of them can supply a second function. Counting the
end intervals, discarded intervals and final remainder gives
\[
                       \int_0^\pi V\dd\ell\le C\alpha .
\]
By Lemma~\ref{condmean}, \(G\) approximates \(F\) to within
\(C\alpha^2\) off the two end intervals of length \(\alpha\).
Consequently \(\int|f-G(T)|^2\dd\widetilde m\le C\alpha\).
Returning to \(m\) costs at most \(C\epsilon\), and replacing
\(T\) by \(S\) keeps the squared error at most \(C\alpha\)
since \(\|S-T\|_2^2\le C\sqrt\epsilon\).

Finally subtract the mean of an arbitrary real \(1\)-Lipschitz
\(f\). Poincaré applied first to \(f\) and then to \(f^2\) yields
\(\int f^2\dm\le1\) and \(\int f^4\dm\le5\).
Clip \(f\) to \([-R,R]\), \(R=\alpha^{-1/4}\).
The \(L^2\) cost is at most \(\sqrt5/R\). Apply the bounded case
to the clipped function divided by \(R\), keeping the sharper
bound \(|H|\le 1/R\) in Lemma~\ref{condmean}. Its approximant
therefore has Lipschitz constant at most \(1/R\). Multiplying
back gives a \(1\)-Lipschitz approximant with total error at most
\(C(R\sqrt\alpha+1/R)\), as required.
\end{proof}

\section{Variational formulation in Lean}\label{lean}

The formal proof of \eqref{main} uses the Neumann variational
values, with the constant mode at index zero. For a real function
\(f\) and a vector field \(g\) with square-integrable components on
\(\Omega\), the condition that \(g\) be the weak gradient of \(f\)
is imposed by testing every coordinate against smooth compactly
supported functions in \(\Omega\). A trial family is a linear map
\(w\mapsto (f_w,g_w)\) from \(\R\times\R^k\) into such pairs, with
\(\int_\Omega f_w^2>0\) for \(w\ne0\). Thus the family has
dimension \(k+1\) even after passage to almost-everywhere classes.
The value \(\mu_k\) is the infimum of the nonnegative numbers \(c\)
for which a trial family satisfies
\[
        \int_\Omega |g_w|^2 \le c \int_\Omega f_w^2
                   \qquad\text{for every } w .
\]
The declaration \texttt{Henrot.checked} in \texttt{Audit.lean}
proves that the admissible set is nonempty, that
\(\mu_0=0<\mu_1\), that the sequence is nondecreasing, and that
\eqref{main} and \(\mu_k/\mu_1\le k^2\) hold under precisely the
domain and index assumptions of Theorem~\ref{henrot}.

The formal argument constructs a smooth first mode on smooth
inner approximations of the domain. It uses a thin slab in place
of each individual level surface. With the normalization
\eqref{norm}, let \(p\) and \(r\) be the densities of the images
of \(|\nabla u|^2\,\mathrm dx\) and of volume under \(u\), away
from zero. Matching the two fields across the slab gives, at
almost every such level,
\[
          3tp-t^3r\le 2\Phi(y) \qquad(t\ge0).
\]
Taking \(t=\Phi(y)/p\) when \(p>0\) at an interior level gives
\(p^3\le r\Phi(y)^2\), precisely the inequality needed in the
one-dimensional comparison. Any atom of volume at zero only
increases the mass of a trial function. Restriction and dilation
of trial families transfer the bound to the original convex set.

The verification takes the variational formula as its starting
definition. The identification with the spectrum of the
self-adjoint operator, the equality cases, the pointwise
surface estimate, the weighted and metric measure extensions,
and the stability and rigidity results remain outside the formal
proof. The
\href{https://github.com/GhoulRabbit/sharp-neumann-eigenvalue-ratios/tree/v3.0/lean}{proof archive}
contains the sources, the verification commands and the output
of the axiom checks.

\Needspace{9\baselineskip}
\section*{Acknowledgment}

I asked for further problems of substantial mathematical interest
and encouraged looking for connections across topics.
Astra, an AI assistant from OpenAI, selected Henrot's conjecture,
developed the comparison at a level and the spectral and rigidity
arguments, and extended the proof to quantitative stability
and concentration. I chose the Euclidean conjecture as the
priority for formal verification. Astra wrote and checked the
Lean development and drafted the manuscript.

\end{document}